\documentclass[11pt]{article}
\usepackage[margin=1.12in]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The critical bubble and ballistic self-avoiding walk on Cayley graphs},
  pdfauthor={Yiheng Fang}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newcommand{\Bub}{\mathcal B}
\newcommand{\W}{\mathcal W}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\Z}{\mathbb Z}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\gap}{\eqref{eq:K}}
\DeclareMathOperator{\Cay}{Cay}
\title{The critical bubble and ballistic self-avoiding walk\\ on Cayley graphs}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Let $C_n(x,y)$ count the $n$-step self-avoiding walks from $x$ to $y$ on a
Cayley graph with connective constant $\mu$. On a nonamenable Cayley graph
we prove that the critical bubble is finite if and only if
$\norm{C_k}_{2\to2}<\mu^k$ for some $k\ge1$. This inequality implies
exponential ballisticity. If it fails, the bubble at fugacity
$(1-1/N)/\mu$ is at least $c_X N^{a/(2a+2b)}$ for every sufficiently
large integer $N$, where $a=-\log\rho$, $b=\log(1+\rho)$ and $\rho$ is
the spectral radius of simple random walk. The proof joins two walks
along a loop-erased random path and counts the possible deletions at both
ends of the join. We also give a weighted quotient criterion and prove the
norm inequality for every generating set when a quotient admits a
nonelementary tree action with locally finite tree or finite edge
stabilizers. The latter result applies to one-ended Cayley graphs with
infinite projection fibres.
\end{abstract}

\section{Introduction}

On a nonamenable Cayley graph the sphere of radius $n$ grows
exponentially in $n$. Each vertex of this sphere can be reached by
a self-avoiding walk of length $n$. How much mass does the uniform
measure on all $n$-step self-avoiding walks from the origin assign
to endpoints close to the origin?
Grimmett and Li \cite[Question~9.1]{GL} ask whether every such graph has
positive speed in the exponential lower-tail sense. The nonamenable case
also appears in a question of Duminil-Copin and Hammond
\cite[Question~5]{DH}. We study this problem through the operator that
counts walks of a given length between two vertices. Our main result
identifies a strict inequality for a single such operator with a
summability condition on the critical two-point function.

\subsection{The bubble and the endpoint operators}
Let $\Gamma$ be an infinite group generated by a finite symmetric set $S$
with $1\notin S$. Write $X=\Cay(\Gamma,S)$, with edges $x\sim xa$ for
$a\in S$, and $\Delta=|S|$. A self-avoiding walk (SAW) is a nearest-neighbour
path with all vertices distinct. Denote by $C_n(x,y)$ the number of
$n$-step SAWs from $x$ to $y$, with $C_0=I$. Put
\[
 c_n=\sum_y C_n(1,y),\qquad
 \mu=\lim_{n\to\infty}c_n^{1/n},\qquad s=\mu^{-1}.
\]
All operator norms are on $\ell^2(\Gamma)$ with counting measure unless
otherwise specified. Set $P=C_1/\Delta$ and $\rho=\norm{P}$. For
$0\le t\le1$ let
\[
 G_t=\sum_{n\ge0}(st)^n C_n,\qquad
 \chi(t)=\sum_x G_t(1,x),\qquad
 \Bub(t)=\sum_x G_t(1,x)^2 .
\]
These are monotone sums, possibly infinite. Thus $\Bub(1)$ is the critical
bubble. We use the following condition throughout the paper.
\begin{equation}\tag{K}\label{eq:K}
 \text{There exists an integer } k\ge1 \text{ such that }
 \norm{C_k}<\mu^k .
\end{equation}
For a uniform $n$-step SAW $\pi_n$ from $o$, we say that $X$ has
\emph{exponential ballisticity} if there are $c,\alpha>0$ such that
\begin{equation}\label{eq:speed}
 \Prob\bigl(d_X(o,\pi_n(n))\le cn\bigr)\le e^{-\alpha n}
 \qquad(n\ge0).
\end{equation}
Left translation makes this condition independent of $o$.

\begin{mainthm}[Critical bubble]\label{thm:main}
On every Cayley graph as above, \gap{} implies \eqref{eq:speed}.
If $X$ is nonamenable, then
\[
 \Bub(1)<\infty\quad\Longleftrightarrow\quad\gap .
\]
More precisely, if $X$ is nonamenable and \gap{} fails, there is a constant
$c_X>0$ such that for every sufficiently large integer $N$,
\begin{equation}\label{eq:power}
 \Bub(1-1/N)\ge c_X N^{a/(2a+2b)},\qquad
 a=-\log\rho,\quad b=\log(1+\rho).
\end{equation}
\end{mainthm}

In particular, on a nonamenable Cayley graph the estimate
$\Bub(1-1/N)=o(N^{a/(2a+2b)})$ along any unbounded sequence implies
\gap{} and hence exponential ballisticity. Whether nonamenability
alone forces the critical bubble to be finite remains open, as does
the general question of Grimmett and Li.

The distinction between two norms of $G_t$ is central here. By reversal,
$\Bub(t)=\norm{G_t\delta_1}_2^2$, where $\delta_1$ is the unit mass at
the identity. Condition \gap{} gives summability of
the operator norms of its terms even at $t=1$. In the reverse direction
we prove that failure of \gap{} forces $\norm{G_t}\ge (1-t)^{-1}$.
We compare this lower bound with an upper bound obtained by joining two
walks sampled with weights from a near-maximizing vector for $G_t$.
Simple random walk separates the inputs, while loop erasure supplies
the joining segment. The cost of reconstructing both deleted pieces is
encoded in a weighted count of marked intervals of the output. This
count is the subject of Section~\ref{sec:join}.

\subsection{Quotients}
There are two ways in which we can use a quotient to prove \gap{}.
For an epimorphism $q:\Gamma\to H$ onto an infinite group, put
\[
 S_H=q(S)\setminus\{1\},\qquad
 w(a)=|\{b\in S:q(b)=a\}|\quad(a\in S_H).
\]
Write $\mu_{H,w}$ for the exponential growth rate of the total weight of
$n$-step SAWs from $1$ in $\Cay(H,S_H)$, each walk receiving the product
of its letter weights. Define the operator on $\ell^2(\Gamma)$ by
\[
 A_+ f(x)=\sum_{b\in S:\,q(b)\ne1}f(xb).
\]

\begin{mainthm}[Weighted quotient]\label{thm:weighted}
If $\norm{A_+}<\mu_{H,w}$, then $X$ satisfies \gap{}.
\end{mainthm}

The norm comparison omits all generators in the kernel. The proof
accounts for arbitrarily long runs of these generators by the same
generating function in a lower bound for $c_n$ and an upper bound for
$\norm{C_n}$.

\begin{mainthm}[Tree action]\label{thm:tree}
Suppose a quotient $Q$ of $\Gamma$ acts by automorphisms on a simplicial
tree with no common fixed point in its geometric realization and no
invariant set of one or two ends. Suppose also that the tree is locally
finite or that its edge stabilizers in $Q$ are finite. Then \gap{} holds
for every finite symmetric generating set of $\Gamma$ excluding $1$.
In particular, this conclusion holds if $\Gamma$ maps onto $A*B$ with
$|A|,|B|\ge2$ and $\max(|A|,|B|)>2$.
\end{mainthm}

The tree action need not be proper. In fact, a walk may spend arbitrarily
many steps over a single tree vertex, and one generator may cross several
tree edges. We use bridges defined by leaves of the projected hull.
Two choices of a short connecting walk allow us to locate the end of a
bridge in a long concatenation. This gives bounds for the mass of
bridges ending near any prescribed ray. An operator estimate then
removes the restriction to a ray.

\subsection{Relation to earlier work}
Nachmias and Peres \cite[Theorems~2 and~4]{NP} proved ballisticity and
the bubble condition under a high-girth hypothesis relative to the
spectral radius. The sufficient inequality
$(\Delta-1)\rho<\mu$ is discussed in \cite[(9.1)]{GL}.
Hutchcroft \cite{Hut} proved critical bubble convergence and ballisticity
for transitive graphs admitting a nonunimodular transitive subgroup of
automorphisms. We use his susceptibility estimates in
Section~\ref{sec:operators}. Panagiotis \cite[Theorem~4]{Pan} deduced
ballisticity from a strict gap between the growth constants for polygons
and walks. Grimmett \cite[Theorem~3.3]{Gr} gives a uniform equivalence
between such a gap and exponential ballisticity. Condition \gap{} implies
the polygon gap directly, as we explain below.

Following work of Li \cite{Li}, Lehner, Lindorfer and Panagiotis
\cite[Theorem~1.3]{LLP} proved exponential ballisticity on every
transitive graph with infinitely many ends. In Theorem~\ref{thm:tree}
the tree structure is available in a quotient. The original graph can
have just one end. Section~\ref{sec:examples} gives one-ended examples
in which every transitive automorphism subgroup is unimodular and the
inequality $(\Delta-1)\rho<\mu$ fails.

The use of loop-erased paths and two-point operators in
Section~\ref{sec:join} is related to the site-percolation arguments of
Pei \cite[Section~6, especially Propositions~6.8 and~6.12]{Pei}.
Pei traces the corresponding bond-percolation arguments to Section~7
of \emph{Nonuniqueness of percolation on nonamenable quasi-transitive
graphs} by OpenAI, cited as reference~[15] there. For SAWs we must
control the multiplicity of a join as a map on words. In particular,
several occurrences of the same inserted word in one output must be
counted separately.

Sections~\ref{sec:operators}--\ref{sec:power} prove
Theorem~\ref{thm:main}. Section~\ref{sec:quotient} proves
Theorem~\ref{thm:weighted}. Sections~\ref{sec:geometry}--\ref{sec:all}
give the independent proof of Theorem~\ref{thm:tree}.
Appendices~\ref{app:search} and~\ref{app:tree} give procedures for
finding a witness to \gap{} under effective hypotheses.

\section{Endpoint norms and susceptibility}\label{sec:operators}

We compare kernels entrywise. For $0\le U\le V$, the inequality
$|Uf|\le V|f|$ gives $\norm U\le\norm V$. A nonnegative kernel with
row sums at most $r$ and column sums at most $d$ has norm at most
$\sqrt{rd}$, by Cauchy--Schwarz in each row followed by summation.
For a bounded symmetric kernel $U$ with nonnegative entries we also have
\begin{equation}\label{eq:positive}
 \norm U=\sup_{\substack{f\ge0\\\norm f_2=1}}\ip f{Uf}.
\end{equation}
Indeed, the absolute value of the quadratic form at $f$ is bounded by
the form at $|f|$, and the absolute quadratic form determines the norm
of a self-adjoint operator.

Reversal makes $C_n$ symmetric, and translation gives it constant row
sum $c_n$. With $b_n=\norm{C_n}$ we have
\begin{equation}\label{eq:split}
 1\le b_n\le c_n,\qquad C_{i+j}\le C_iC_j .
\end{equation}
The first inequality follows by taking a geodesic of length $n$, which
exists since balls are finite. The second assertion follows by splitting
a walk after $i$ steps. Both $b_n$ and $c_n$ are therefore
submultiplicative. For either sequence $u_n$, writing $n=qk+r$ with
$0\le r<k$ gives $u_n\le u_k^q u_r$ and hence
$\lim u_n^{1/n}=\inf_{k\ge1}u_k^{1/k}$. In particular $c_n\ge\mu^n$,
so that
\[
 F_X(z)=\sum_{n\ge0} c_nz^n
\]
converges for $0\le z<s$ and diverges at $s$. Also $\mu\le\Delta-1$
by excluding immediate reversals.

\begin{proposition}\label{prop:equiv}
For every $X$, condition \gap{} is equivalent to each of
\begin{equation}\label{eq:uniform}
 \sum_{n\ge0}s^n b_n<\infty,\qquad
 \sup_{N\ge0}\left\|\sum_{n=0}^N s^n C_n\right\|<\infty .
\end{equation}
It implies $\Bub(1)<\infty$ and exponential ballisticity.
\end{proposition}

\begin{proof}
Given a witness $k$, put $\ell=b_k^{1/k}<\mu$ and
$M_0=\max_{0\le r<k}b_r\ell^{-r}$. Division into blocks gives
$b_n\le M_0\ell^n$, proving both bounds. Conversely, for
$U_N=\sum_{i=0}^N s^iC_i$, the $N+1$ splits of length $N$ give
\[
 U_N^2\ge(N+1)s^NC_N .
\]
Thus a uniform norm bound forces $s^N b_N<1$ for large $N$. Applying
$U_N$ to the unit mass at $1$ and using monotone convergence of the
squared entries proves bubble convergence.

A ball of radius $\lfloor cn\rfloor$ has at most $(1+\Delta)^{cn}$
vertices, by allowing a stay at each step. Cauchy--Schwarz on this
ball gives
\[
 \Prob\bigl(d_X(o,\pi_n(n))\le cn\bigr)
 \le (1+\Delta)^{cn/2}\frac{b_n}{c_n}
 \le M_0\left((1+\Delta)^{c/2}\frac{\ell}{\mu}\right)^n .
\]
Choose $c>0$ so that the base is $e^{-2\alpha}<1$. This gives
\eqref{eq:speed} for large $n$. Decrease $c$ until $cn<1$ for the
remaining positive lengths, for which a return to $o$ is impossible.
At $n=0$ equality holds.
\end{proof}

Two further consequences explain the strength of the norm inequality.
For $n\ge2$ the number of simple unoriented cycles of length $n+1$
through $o$ is $\tfrac12\sum_{y\sim o}C_n(o,y)\le\Delta b_n/2$, by
deleting the closing edge in either orientation. Thus \gap{} gives a
strict polygon growth gap. Moreover, if walks are only required to
avoid repetitions at time differences at most $k$, their endpoint
kernel at time $qk+r$, $0\le r<k$, is bounded by $C_k^q C_r$.
For a witness $k$ the upper exponential growth rate of these norms is
at most $b_k^{1/k}<\mu$.

\subsection{The spectral radius and a lower bound for the two-point operator}
Nonamenability means that some $h>0$ satisfies
$|\partial_E A|\ge h|A|$ for every finite vertex set $A$, where
$\partial_E A$ consists of edges with exactly one endpoint in $A$.
For finitely supported $f\ge0$, integrate this inequality over the
level sets $\{x:f(x)^2>t\}$ and count each edge once. This gives
\[
 h\norm f_2^2
 \le\sum_{\{x,y\}:\,x\sim y}|f(x)^2-f(y)^2|
 \le\bigl(2\Delta\norm f_2^2\ip f{(\Delta I-C_1)f}\bigr)^{1/2}.
\]
The last step uses Cauchy--Schwarz on the differences and sums of
$f(x),f(y)$. By \eqref{eq:positive}, density and testing $P$ on a point
mass,
\begin{equation}\label{eq:rho}
 \Delta^{-1/2}\le\rho\le 1-\frac{h^2}{2\Delta^2}<1 .
\end{equation}

The next bound uses no assumption on $\rho$. Its point is that the
operators $C_n$ need not have a common near-maximizing vector.
\begin{lemma}\label{lem:lower}
If \gap{} fails, then $\norm{G_t}\ge(1-t)^{-1}$ for $0<t<1$.
\end{lemma}
\begin{proof}
Fix $k\ge1$ and put $U=\sum_{i=0}^k(st)^iC_i$. For $\ell\ge1$ and
$0\le n\le k\ell$, splitting at every ordered list of $\ell$ lengths
with sum $n$ gives
\[
 U^\ell\ge
 \left([x^n](1+tx+\cdots+t^kx^k)^\ell\right)s^n C_n ,
\]
where $[x^n]$ extracts a coefficient. Some coefficient is at least
$(\sum_{i=0}^k t^i)^\ell/(k\ell+1)$. Since $s^nb_n\ge1$ for every
$n$, the same lower bound holds for $\norm{U^\ell}\le\norm{G_t}^\ell$.
Take $\ell$th roots, let $\ell\to\infty$ and then let $k\to\infty$.
\end{proof}

\subsection{The susceptibility bound}
We give the zero-tilt argument of Hutchcroft
\cite[Lemmas~3.2 and~3.4]{Hut} in the normalization needed here.

\begin{lemma}\label{lem:sus}
For $0<r,t<1$ and $n\ge0$,
\begin{equation}\label{eq:sus}
 \chi(rt)\le\frac{\Bub(t)}{1-r},\qquad
 \sqrt{c_n(st)^n}\le e\Bub(t).
\end{equation}
The coefficient inequality also holds at $t=1$.
\end{lemma}
\begin{proof}
Take two SAWs from $1$ with step weight $st$ and cut both at the common
vertex occurring last on the first walk. Summed over the cut vertex,
the prefix pairs have total weight at most $\Bub(t)$. The tails meet
only at this vertex. Reversing the first tail and adjoining the second
therefore gives a SAW. For total tail length $j$ and a specified split
index there are at most $c_j$ possibilities, since a word has exactly
one translate putting its split at the given vertex. The prefixes,
word and split index recover both walks, also when a tail is empty.
Consequently
\[
 \chi(t)^2\le\Bub(t)\sum_{j\ge0}(j+1)c_j(st)^j
             =\Bub(t)(t\chi(t))' .
\]
Differentiation is valid inside the radius of convergence. Integrating
$-(1/(u\chi(u)))'\ge1/(u^2\Bub(t))$ from $rt$ to $t$ gives
\[
 \frac1{rt\chi(rt)}-\frac1{t\chi(t)}
 \ge\frac{1-r}{rt\Bub(t)},
\]
which proves the first inequality.

Write $d_j=c_j(st)^j$. For $n\ge1$ take $r=n/(n+1)$. Then
$\sum_{j=0}^n d_j\le e\chi(rt)\le e(n+1)\Bub(t)$, since $r^{-j}\le e$
for $j\le n$. Average
$\sqrt{d_n}\le\sqrt{d_jd_{n-j}}\le(d_j+d_{n-j})/2$ over these $j$.
The case $n=0$ follows from $\Bub(t)\ge1$, and the endpoint follows by
monotone convergence.
\end{proof}

\section{Joining two walks along a random path}\label{sec:join}

For a fugacity $0<z<1$ and an integer cutoff $m\ge0$, write
\[
 G=\sum_{i=0}^m z^i C_i,\qquad g(x)=G(1,x),\qquad
 H=\norm g_2^2,\qquad M=\norm G .
\]
Let $X_j(z)=\sum_{i=0}^j c_i z^i$ be the truncated row sum.
Here $H$ denotes a scalar. We will apply the following estimate with
$z=st$ and $m\to\infty$. The finite form will also be useful in
Appendix~\ref{app:search}.

\begin{lemma}[Joining inequality]\label{lem:join}
Let $L\ge1$ be an integer and set
\[
 A=\frac{L(L+1)}2,\qquad Q_L=AH\rho^L,\qquad
 D_z=\rho+\frac1{\Delta z}.
\]
Then
\begin{equation}\label{eq:join}
 \frac{M^2}{4}\le M^2H\rho^L+
 X_{2m+L}(z)\bigl(4M Q_L+2LAH D_z^L\bigr).
\end{equation}
For $z<s$ this holds also for $m=\infty$, with $X_\infty(z)=F_X(z)$.
\end{lemma}

The first term pays for intersections between the two inputs. The
remaining terms bound the mass that can arrive at any one output,
summed over the location of the inserted interval. We first construct
the weights that appear in this sum.

\subsection{Weights of segments of the loop erasure}
For a word $p$ in $S$ write $[p]$ for its product and $\bar p$ for the
word read backwards with each letter inverted. Let $R_p f(x)=f(x[p])$,
using $R_y$ also for right translation by an element $y$. Then
$R_{pr}=R_pR_r$ and $R_{\bar p}=R_p^*$ are isometries. Write $\W_m$
for the SAW words of length at most $m$, including the empty word.
Thus $G=\sum_{p\in\W_m}z^{|p|}R_p$.

Take independent uniform letters $a_1,\ldots,a_L$ and set
$W_i=[a_1\cdots a_i]$, with $W_0=1$. Retain the last index of a visit
to $1$. After each retained $i<L$, retain the last index of a visit to
$W_{i+1}$. These indices increase to $L$. Each retained vertex occurs
at its last visit and the next is reached by $a_{i+1}$. We obtain a
simple path from $1$ to $W_L$, possibly a singleton.

For $0\le u<v\le L$ let $E_{uv}(\gamma)$ indicate that both indices
are retained and the word on the retained path from $u$ to $v$ is
$\gamma$. Define
\begin{align}
 \nu(\gamma)&=\sum_{u<v}\E\bigl[g(W_u)g(W_L^{-1}W_v)
                         E_{uv}(\gamma)\bigr],\label{eq:nu}\\
 T&=\sum_{1\le|\gamma|\le L}\nu(\gamma)R_\gamma .\notag
\end{align}
We take $\nu$ to be zero outside this range of lengths. The two
factors $g$ count candidates for the portions removed from the inputs.

\begin{lemma}\label{lem:segment}
We have $\norm T\le Q_L$. For each specified word $\gamma$ of length
$1\le d\le L$,
\begin{equation}\label{eq:word}
 \nu(\gamma)\le AH\binom Ld\Delta^{-d}\rho^{L-d}.
\end{equation}
\end{lemma}
\begin{proof}
For each pair $u,v$ there is at most one segment, of product
$W_u^{-1}W_v$. Grouping by product and dropping retention gives
\[
 T\le\sum_{u<v}(P^u g)(1)\, P^{v-u}\,(P^{L-v}g)(1).
\]
Indeed $W_u$, $W_u^{-1}W_v$ and $W_v^{-1}W_L$ depend on disjoint
blocks of letters, and the last product has inversion-invariant law.
Since $(P^i g)(1)\le\rho^i\sqrt H$, each term has norm at most
$H\rho^L$.

Now fix $u,v$ and let $l=v-u$. If $l<d$ the event is empty.
Otherwise the letters immediately after the $d$ nonfinal retained
indices of this segment must spell $\gamma$. Between each such
letter and the next retained index the skipped letters have product
$1$, since that index is a visit to the vertex just reached. This
includes the gap ending at $v$. Thus deleting the $d$ specified
positions leaves a middle word of product $1$. For any fixed choice of
positions these necessary conditions concern only the middle block
and have probability
\[
 \Delta^{-d}P^{l-d}(1,1)\le\Delta^{-d}\rho^{l-d}.
\]
Sum over at most $\binom ld$ choices and multiply by the independent
outside expectations, whose product is at most $H\rho^{L-l}$.
Summing over the $A$ pairs yields \eqref{eq:word}.
\end{proof}

\subsection{Choosing the inputs}
For any word $p$ let
\[
 \Phi(p)=\sum_{\substack{p=p_1\gamma p_2\\|\gamma|\ge1}}
                  z^{-|\gamma|}\nu(\gamma).
\]
The summands are indexed by intervals of positions. Splitting at
the ends of a marked interval gives
\begin{equation}\label{eq:marked}
 \sum_{p\in\W_m}z^{|p|}\Phi(p)R_p\le GTG .
\end{equation}
Indeed, the two outside words belong to $\W_m$ and the weight is
$z^{|p_1|+|p_2|}\nu(\gamma)$. The right side allows arbitrary
concatenations and drops the total length bound.

Let $\mathcal D=\{p\in\W_m:\Phi(p)\le2MQ_L\}$. By \eqref{eq:marked},
the part of $G$ on the complement has norm at most
$M^2 Q_L/(2MQ_L)=M/2$. For $0<\epsilon<M/2$, choose a nonnegative
unit vector $f$ with $\ip f{Gf}>M-\epsilon$, using \eqref{eq:positive}.
Set
\[
 \omega(p)=z^{|p|}\ip f{R_p f},\qquad
 \sum_{p\in\mathcal D}\omega(p)>M/2-\epsilon .
\]
The matrix coefficient lies in $[0,1]$ and is unchanged by reversal
and inversion of the word.

Use ordered inputs $p,r\in\mathcal D$ of mass $\omega(p)\omega(r)$,
independently of the random path $W$. Place $p$ with endpoint $1$,
and let $U$ be its vertex list in reverse order, the path of $\bar p$
from $1$. Let $V$ be the vertex list of $r$ from $1$ and place $r$
along $W_L V$. We also use these lists to denote their vertex sets.

For either orientation the mass of inputs whose path from $1$ visits
$x$ is at most
\begin{align}
 \sum_{\substack{d\in\W_m\\{[d]}=x}}z^{|d|}
 \sum_{e\in\W_m} z^{|e|}\ip f{R_dR_e f}
 &=g(x)\ip f{R_xG f}\le M g(x).\label{eq:visit}
\end{align}
Here we split at the visit and allow all suffixes independently.
For $U$, the reversed words are distinct SAWs of unchanged weight,
so this enlargement does not require reversal invariance of
$\mathcal D$.

Discard the pairs for which $U\cap W_L V\ne\varnothing$. At a fixed
common vertex $x$, apply \eqref{eq:visit} at $x$ and $W_L^{-1}x$.
Summing over possible intersections, the expected discarded mass is
at most
\begin{equation}\label{eq:discard}
 M^2\sum_x g(x)\E g(W_L^{-1}x)
 =M^2\ip g{(\mathcal I P\mathcal I)^L g}
 \le M^2 H\rho^L ,
\end{equation}
where $\mathcal I f(x)=f(x^{-1})$. Indeed, $\mathcal I$ is unitary
and $\mathcal I P\mathcal I$ averages $f(a^{-1}x)$ over $a\in S$.
This step keeps the factor $M^2$ even when the row sum of $G$ is
much larger.

\subsection{Forming the output}
For a surviving pair the retained path starts in $U$ and ends in
$W_L V$, and these sets are disjoint. Let $u$ be the last retained
index meeting $U$, and $v$ the first subsequent retained index
meeting $W_L V$. There are unique $i,j$, indexed from zero, with
$W_u=U_i$ and $W_v=W_L V_j$. Write
\[
 p=p_1\bar d,\quad r=e r_2,\qquad
 |d|=i,\quad |e|=j,\qquad [d]=W_u,\quad [e]=W_L^{-1}W_v .
\]
Let $\gamma$ be the retained segment from $u$ to $v$. The output
word is
\[
 w=p_1\gamma r_2 .
\]
In the placement just described, $p_1$ ends at $W_u$ and $r_2$
starts at $W_v$. The segment is simple and its interior avoids both
entire inputs by the two contact choices. Thus $w$ is a SAW word of
length at most $2m+L$, also when surviving or deleted pieces are empty.
Translate the result to start at $1$.

Intervals entirely in the surviving pieces contribute at most
$\Phi(p)+\Phi(r)\le4MQ_L$ to $\Phi(w)$. Every other interval touches
an inserted letter. At length $h$ there are at most $|\gamma|+h-1$
such starting positions, with just one word at each position. Only
$h\le L$ contribute. By \eqref{eq:word} and the binomial theorem,
\begin{align}
 \Phi(w)&\le4MQ_L+
    2L\sum_{h=1}^L z^{-h}\max_{|\sigma|=h}\nu(\sigma)\notag\\
 &\le4MQ_L+2LAH D_z^L .\label{eq:output}
\end{align}

\subsection{Counting preimages}
Fix $w$ and the offset and length of the inserted interval. This
determines $p_1,\gamma,r_2$. For a fixed realization of $W$ and
fixed indices $u<v$, a preimage requires $E_{uv}(\gamma)=1$.
Within this class the deleted pair $(d,e)$ determines the inputs by
\[
 (d,e)\longmapsto(p_1\bar d,e r_2).
\]
It also determines the cut lengths, and the placement is forced.
The mass of this preimage is at most
$z^{|w|-|\gamma|}z^{|d|+|e|}$, since both matrix coefficients are
at most one. Sum over all $d,e\in\W_m$ with the required products,
allowing incompatible choices. This bounds the mass by
\[
 z^{|w|-|\gamma|}g(W_u)g(W_L^{-1}W_v)E_{uv}(\gamma).
\]
Averaging over $W$ and summing the index pairs gives at most
$z^{|w|-|\gamma|}\nu(\gamma)$ at this mark by \eqref{eq:nu}.
Summing over all marks of $w$ gives $z^{|w|}\Phi(w)$. This calculation
counts identical segments at different positions and sums over all
random paths giving the same marked output.

\begin{proof}[Conclusion of the proof of Lemma~\ref{lem:join}]
Sum the last bound over attainable outputs and use \eqref{eq:output}.
Adding \eqref{eq:discard} accounts for the full input mass, so
\[
 (M/2-\epsilon)^2\le M^2 H\rho^L+
 X_{2m+L}(z)\bigl(4MQ_L+2LAH D_z^L\bigr).
\]
Let $\epsilon\downarrow0$. For fixed $z=st<s$, the tail
$\sum_{i>m}c_i z^i$ tends to zero and bounds both $\norm{G_t-G}$
and the $\ell^2$ distance between the first rows. Hence
$M\to\norm{G_t}$, $H\to\Bub(t)$ and $X_{2m+L}(z)\to\chi(t)$
at each fixed $L$. Taking this limit in the scalar inequality proves
the infinite version.
\end{proof}

\section{Polynomial divergence of the bubble}\label{sec:power}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Proposition~\ref{prop:equiv} gives the implications from \gap{}.
Suppose that $X$ is nonamenable and \gap{} fails. For an integer
$N\ge4\Delta$, put
\[
 t=1-2/N,\qquad t'=1-1/N,\qquad B=\Bub(t'),\qquad z=st .
\]
Use Lemma~\ref{lem:join} with $m=\infty$. Lemma~\ref{lem:lower},
the row sum bound and \eqref{eq:sus} with ratio $t/t'$ give
\[
 N/2\le M=\norm{G_t}\le\chi(t)\le(N-1)B,\qquad
 1\le H=\Bub(t)\le B .
\]
Thus $\chi(t)/M\le2B$ and $\chi(t)/M^2\le4B/N$. Divide
\eqref{eq:join} by $M^2$ and use $A\le L^2$ to obtain
\begin{equation}\label{eq:balance}
 \frac14\le B^2\left((1+8L^2)\rho^L+\frac{8L^3}{N}D_z^L\right).
\end{equation}
In particular the discarded pairs cost only $H\rho^L$ before
enlarging this term to $B^2\rho^L$.

The bound $\mu\le\Delta-1$ leaves room to absorb the powers of $L$.
Indeed $t\ge1-1/(2\Delta)$, whence
\[
 D_z=\rho+\frac{\mu}{\Delta t}
 \le\rho+\frac{1-1/\Delta}{1-1/(2\Delta)}
 \le1+\rho-\frac1{2\Delta}=:e^{b_*}.
\]
By \eqref{eq:rho}, $0<b_*<b$ and $a>0$. Choose
\[
 \lambda=\frac1{a+b_*},\quad L=\lfloor\lambda\log N\rfloor,\quad
 \beta=\frac{a}{a+b},\quad \delta=a\lambda-\beta>0 .
\]
For $N\ge\max(4\Delta,e^{1/\lambda})$ we have $L\ge1$ and
\[
 \rho^L\le e^aN^{-\beta-\delta},\qquad
 D_z^L/N\le N^{-1+b_*\lambda}=N^{-\beta-\delta}.
\]
Use $x^j e^{-\delta x}\le j!\delta^{-j}$ at $x=\log N$ for $j=2,3$
in \eqref{eq:balance}. We obtain
\[
 \frac14\le C_X B^2 N^{-\beta},\qquad
 C_X=e^a(1+16\lambda^2/\delta^2)+48\lambda^3/\delta^3 .
\]
This is \eqref{eq:power} with $c_X=1/(2\sqrt{C_X})$. In particular
$\Bub(1)=\infty$ by monotonicity, proving the equivalence.
\end{proof}

\section{The weighted quotient criterion}\label{sec:quotient}

\begin{proof}[Proof of Theorem~\ref{thm:weighted}]
Write $S_0=S\cap\ker q$ and $Y=\Cay(\langle S_0\rangle,S_0)$.
Let $y_j$ count the $j$-step SAWs in $Y$ from $1$, with $y_0=1$, and
put $F_Y(z)=\sum_{j\ge0}y_j z^j$. The kernel $D_j$ on $\Gamma$ of
SAWs using only letters of $S_0$ is a copy of the corresponding
kernel of $Y$ on each left coset. Thus $\norm{D_j}\le y_j$.
This includes the case $S_0=\varnothing$.

Call a letter moving if it lies outside $S_0$. Every word splits
uniquely at its $k$ moving letters into $k+1$ stationary runs, any of
which may be empty. Let $h_k$ be the total weight of $k$-step SAWs
from $1$ in the quotient, with $h_0=1$. These numbers are positive
since $H$ is infinite, and submultiplicative by splitting and translating.
Thus $\mu_{H,w}=\inf_{k\ge1}h_k^{1/k}$ is their exponential rate and
$F_{H,w}(u)=\sum_{k\ge0}h_k u^k$ diverges for $u\ge1/\mu_{H,w}$.

Fix a quotient SAW with letters $a_1,\ldots,a_k$. Choose a lift of
each moving letter independently and insert arbitrary SAWs of $Y$
as stationary runs, translated to the current vertex. Run $i$ projects
to $a_1\cdots a_i$ for $0\le i\le k$. These fibres are distinct, so
the resulting walk is self-avoiding. The unique split recovers all
choices. Coefficientwise we obtain
\[
 F_X(z)\ge\sum_{k\ge0}h_k z^k F_Y(z)^{k+1}.
\]
For $0<z<s$ the term $k=0$ gives $F_Y(z)<\infty$. The right side
then equals $F_Y(z)F_{H,w}(zF_Y(z))$, so $zF_Y(z)<1/\mu_{H,w}$.
Monotone convergence as $z\uparrow s$ yields
\begin{equation}\label{eq:stationary}
 sF_Y(s)\le1/\mu_{H,w},\qquad F_Y(s)<\infty .
\end{equation}
This limit is valid also for an infinite stationary subgroup.

For an upper bound keep self-avoidance within each stationary run
and drop all other exclusions. At length $n$ we get
\[
 C_n\le
 \sum_{\substack{k,j_0,\ldots,j_k\ge0\\k+j_0+\cdots+j_k=n}}
 D_{j_0}A_+D_{j_1}\cdots A_+D_{j_k}.
\]
Taking norms and rearranging nonnegative scalar sums gives
\[
 \sum_{n\ge0}s^n b_n
 \le F_Y(s)\sum_{k\ge0}\bigl(\norm{A_+}sF_Y(s)\bigr)^k<\infty
\]
by \eqref{eq:stationary} and the hypothesis. Apply
Proposition~\ref{prop:equiv}.
\end{proof}

For a Cartesian product with separate generators, projection onto
one factor gives weights one, and $A_+$ is a direct sum of copies
of the adjacency operator of that factor. In particular the other
factor may have arbitrarily large degree.

\section{Tree actions and connecting walks}\label{sec:geometry}

We now assume the hypotheses of Theorem~\ref{thm:tree} and use the
left action of $\Gamma$ through $Q$. An end of a tree is a class of
infinite simple rays sharing a tail. A direction at a vertex is a
component of the complement of that vertex. We first choose a base
vertex $o_T$ with two directions and construct connecting walks with
prescribed behaviour at both ends. All distances in the final tree
will count edges.

\subsection{An axis with controlled prefixes}
Subdivide edges to prevent inversions. We claim that there is a word
$h$ and an edge midpoint $o_T$ on a line such that successive prefix
images of $o_T$ under repetitions of $h$ advance strictly along the
line, and repetitions of $\bar h$ advance in the opposite direction.

If a generator $a$ fixes no vertex, take $v$ minimizing $d(v,av)$.
The segments from $v$ to $av$ and $a^{-1}v$ start differently.
Otherwise their common first neighbour $w$ and its image $aw$ lie
one edge in from the two ends of $[v,av]$. This lowers the displacement
by two when the minimum is at least two, and a minimum of one would
give an inversion. The translates of $[v,av]$ by powers of $a$ thus
concatenate to a line. Take $h=a$ and any edge midpoint on it.

Suppose now that all generators fix vertices. Their fixed subtrees
cannot be pairwise intersecting. Indeed, the nearest vertex of a
subtree to a root lies on every path from the root into that subtree.
For a finite pairwise intersecting family, choose the furthest of
these nearest vertices. Comparing on paths to pairwise intersections
shows that it belongs to all the subtrees, contrary to the hypothesis.
Take a shortest segment $[u,v]$ between the disjoint fixed subtrees
of $a,b$, respectively, and an edge midpoint $o_T$ on it. The paths
from $o_T$ to $a^{\pm1}o_T$ start towards $u$, since $a$ moves the
first edge from $u$ towards $v$ off the segment by minimality.
The paths to $b^{\pm1}o_T$ start towards $v$ by the same reasoning.
For $h=ab$ the translated step segments concatenate without
backtracking in the doubly infinite repetition. Indeed, translating
each junction back to $o_T$ gives opposite directions for the inverse
of the preceding letter and the next letter. This proves the claim.

Subdivide all edges once more, making $o_T$ a vertex. Let $T$ be the
convex hull of its orbit, with the subdivided edges given unit length.
It contains the line just constructed, so $o_T$ and all its translates
have degree two in $T$. The ends of $T$ embed equivariantly in the
original end space, and finite edge stabilizers remain finite. Write
\[
 p(x)=xo_T,\qquad L=\max_{a\in S}d_T(o_T,p(a))\ge1 .
\]
This notation for $L$ will be used throughout the tree argument.
Individual jumps may have length zero.

\begin{lemma}[Connecting walks]\label{lem:connect}
For each ordered pair of directions at $o_T$ there are two SAWs from
$1$ with the following properties.
\begin{enumerate}
\item All projections after the start lie in the first direction.
For the reversed walk translated to start at $1$, all projections
after the start lie in the second direction.
\item The geodesics from $o_T$ to the two terminal projections have
a first differing edge before either geodesic terminates.
\end{enumerate}
We may fix uniform bounds $M$ on the walk lengths and $P_0$ on the
index of the first differing edge, counting from one.
\end{lemma}

\begin{proof}
Choose $H,K$ from $h,\bar h$ pointing forward in the first and second
directions, respectively. Use the same symbols for their group
elements. Let $\eta_H,\eta_K$ be their backward ends. Every end orbit
has size at least three. Choose words $g_1,g_2$ such that
$\eta_H,g_1\eta_K,g_2\eta_K$ are distinct. Consider the words
\[
 H^N g_i K^{-N}\qquad (i=1,2),
\]
where the negative power is read using the inverse word.
Translate their projected paths by $H^{-N}$. The first portion now
comes strictly in along the backward $H$-ray to $o_T$. Each middle
portion stays in a fixed finite subtree, and the final portion goes
strictly out on the ray from $g_i o_T$ towards $g_i\eta_K$.
Take a finite subtree containing the middle portions, the three ray
origins and all pairwise overlaps of the rays. The three remaining
tails are disjoint and leave the subtree in different components.
For large $N$ the initial and terminal vertices lie strictly out on
these tails. All subsequent projections lie on the inward side of
the initial point, and reading backwards gives the same assertion
at each terminal point. The endpoint geodesics split inside the
finite subtree. Undoing the translation gives the prescribed
directions, since the reversed word begins with $K^N$.

Erase loops at repeated vertices in the Cayley graph. This keeps the
endpoints and a subsequence of the vertices, preserving both assertions.
Fix the two resulting walks for each of the four direction pairs
and take the indicated maxima.
\end{proof}

\subsection{Bridges and concatenation}
The projected hull of a walk is the smallest subtree containing its
projected vertices. It is the union of those vertices and the geodesics
of the individual steps. Each leaf is visited in projection, and we
count a singleton as a leaf.

\begin{definition}
A \emph{bridge} is a SAW whose two endpoint projections are distinct
leaves of its projected hull. Its \emph{type} is the ordered pair of
inward directions at the two leaves, transported to $o_T$ by the
inverses of the respective group endpoints.
\end{definition}

The definition permits repeated visits to either leaf in projection.
For $v\in T$ write $b(v)$ for the sum of $s^{|\pi|}$ over bridges
$\pi$ from $1$ ending over $v$, so $b(o_T)=0$. Root $T$ at $o_T$ and
order its vertices by inclusion of their root paths.

Concatenate $\ell$ bridges of one type by left translation, inserting
one of the walks of Lemma~\ref{lem:connect} between successive bridges.
Choose its initial direction opposite to the preceding terminal inward
direction, and its reversed initial direction opposite to the next
initial inward direction. All comparisons are made after translating
the junction back to $1$. The successive displacement geodesics
concatenate without backtracking. At a junction the two adjacent hulls
lie on opposite sides apart from the junction itself. The sides are
nested along the concatenated geodesic, so all earlier hulls lie behind
the junction and all later ones beyond it. Nonadjacent hulls are
disjoint. Each connecting walk visits either endpoint projection only
at the corresponding end. Thus even a bridge with repeated visits to
a terminal fibre creates no additional intersection at the join.
The concatenation is a SAW.

Suppose a specified family of bridges of one type is used, with a
fixed rule choosing connectors, and let $W_z$ be its total weight
from $1$ at fugacity $z$. If every output admits at most
$D^{\ell-1}$ decodings, then for $0<z<s$,
\begin{equation}\label{eq:decode}
 z^{M(\ell-1)} W_z^\ell\le D^{\ell-1}F_X(z),
 \qquad W_s\le D s^{-M}.
\end{equation}
The first inequality uses $z\le1$ and the bound on added lengths.
Take $\ell$th roots, let $\ell\to\infty$ and then let $z\uparrow s$
to get the second.

For decoding, suppose we know the terminal node of the first bridge
on the final displacement geodesic. The first projected vertex in
the component beyond that node towards the final endpoint is the
first step of the connector. This identifies the bridge even when
some steps jump across edges. Guessing the connector then gives
its length, so we can remove it and translate the remaining walk
back to start at $1$.

\section{Bridge mass near a ray}\label{sec:ray}

We seek an operator bound with a tail tending to zero as the
projected displacement grows. We first impose a direction by fixing
an end of the tree. The principal counting step is to bound the mass
on a ray more sharply than the total mass in the tree.

\subsection{Antichains and deviations}
If allowable terminal nodes form an antichain $\mathcal P$, at most
one lies on the final displacement geodesic. Use a single fixed
connector for each type. By successive decoding, \eqref{eq:decode}
holds with $D=1$. Summing over the four types gives
\begin{equation}\label{eq:antichain}
 \sum_{v\in\mathcal P} b(v)\le C,\qquad C=4s^{-M}.
\end{equation}
For $u\in T$ let $V(u)$ be the supremum of these sums over antichains
in the descendants of $u$, including $u$. By taking unions of
near-optimal antichains for finitely many children,
\[
 \sum_{v:\,v\text{ child of }u}V(v)\le V(u).
\]
The tree is countable since it is the hull of a countable orbit.
At every vertex with children designate one child maximizing $V$.
Summability ensures a maximum, and ties may be broken arbitrarily.
Call a step to any other child a deviation, and write $k(v)$ for the
number of deviations on the path from $o_T$ to $v$. A deviation
at least halves $V$, since a sibling has at least as large a value.
Hence
\begin{equation}\label{eq:deviation}
 b(v)\le V(v)\le C2^{-k(v)}.
\end{equation}

\begin{lemma}\label{lem:levels}
For every $k\ge0$,
\begin{equation}\label{eq:levels}
 \sum_{v:\,k(v)=k} b(v)\le 2P_0 C .
\end{equation}
\end{lemma}
\begin{proof}
Fix a type and concatenate bridges with terminal count $k$. At
each nonfinal bridge choose a connector forcing a deviation in the
first $P_0$ geodesic edges after that bridge. For this choice view the
current bridge and its continuation in coordinates translated by
the inverse of the actual start of the current bridge. In these
coordinates the two possible geodesic extensions go outwards and
split within $P_0$ edges. At most one can follow designated children
throughout this initial portion. Use a fixed rule when both work.

On the displacement geodesic of the remaining output, the $(k+1)$st
deviation therefore occurs from one to $P_0$ edges after the current
bridge ends. There are at most $P_0$ possible terminal nodes and then
two possible connectors. Resetting coordinates after each removal
allows the same count at every stage, without any equivariance
assumption on the designated children. Use $D=2P_0$ in
\eqref{eq:decode} and sum over types.
\end{proof}

\begin{lemma}\label{lem:ray}
For each integer $R\ge0$ there is $C_R<\infty$ such that for every
ray $\xi$ from $o_T$ and $k\ge0$,
\begin{equation}\label{eq:ray}
 \sum_{\substack{k(v)=k\\d_T(v,\xi)\le R}} b(v)\le C_R 2^{-k}.
\end{equation}
\end{lemma}
\begin{proof}
First restrict to vertices on the ray. They share the prefix through
the $k$th deviation, with the root used for $k=0$. Denote its last
vertex by $u$, ignoring an empty family. Append to each bridge a
connector starting on the free side of its terminal leaf and leaving
the ray within $P_0$ geodesic edges. This is possible by fixing either
reversed direction and using the split in Lemma~\ref{lem:connect}.
The extended walk is again a bridge.

Classify these extensions by the original terminal depth modulo
$P_0$, the number of appended steps and the tree displacement of
the connector. There are at most $P_0LM^2$ classes. In one class,
the distinct extended terminal nodes form an antichain below $u$.
Indeed, equal original depths give equal extended depths, and for
different original depths the intervals of possible departure edges
on the ray are disjoint. The appended length is known, so deleting
the extension recovers the original walk. Thus the mass on the ray
is at most
\[
 P_0LM^2s^{-M} V(u)\le P_0LM^2s^{-M}C2^{-k}.
\]

For each $1\le j\le R$, the vertices at distance exactly $j$ from
the ray already form an antichain, since distance increases strictly
along descendants off the ray. Those of count $k$ share the ray
prefix through deviation $\max(0,k-j)$, as at most $j$ deviations
occur from departure onwards. If this prefix does not exist the
family is empty. Otherwise its mass is at most $C2^{j-k}$ by
\eqref{eq:deviation} applied at the end of the prefix. Sum over $j$.
\end{proof}

\subsection{Bridges oriented by an end}
Fix an end $\eta$ of $T$, and write $[v,\eta)$ for the ray from $v$
to $\eta$. Let $D_R(x,y)$ sum the critical weights of bridges from
$x$ to $y$ satisfying
\[
 d_T\bigl(p(x),[p(y),\eta)\bigr)\le R .
\]
For any bridge kernel a subscript $\ge d$ restricts the sum to tree
displacement $d_T(p(x),p(y))\ge d$.

\begin{proposition}\label{prop:oriented}
Uniformly in $\eta$,
\[
 \norm{D_R}<\infty,\qquad \lim_{d\to\infty}\norm{D_{R,\ge d}}=0.
\]
\end{proposition}
\begin{proof}
Split the kernel by $k=k(p(y^{-1}x))$. For a fixed column $y$,
reverse each bridge and translate by $y^{-1}$. The resulting bridges
start at $1$ and end within $R$ of the ray $[o_T,y^{-1}\eta)$.
Lemma~\ref{lem:ray} bounds the column sum by $C_R2^{-k}$.
For a fixed row $x$, the same map remains injective as $y$ varies,
since the endpoint $y^{-1}x$ determines $y$. Dropping the ray
condition and using Lemma~\ref{lem:levels} bounds the row sum by
$2P_0 C$. Thus the norm for this $k$ is at most
$\sqrt{2P_0 C C_R}\,2^{-k/2}$, summable in $k$.

With the displacement restriction, the row bound for each $k$ can
be replaced by the tail of \eqref{eq:levels} over vertices at depth
at least $d$. It tends to zero. Dominated convergence in the sum of
norms proves the assertion.
\end{proof}

\section{From oriented bridges to all walks}\label{sec:all}

\subsection{Access to a direction outside the hull}
For a bridge hull $W$ let $t$ be its last vertex towards $\eta$.
Equivalently, all rays from $W$ to $\eta$ leave $W$ at $t$.
Indeed, two such rays merge on the segment joining their starting
vertices, which lies in $W$. The direction at $t$ towards $\eta$
misses $W$. The vertex $t$ need not be visited in projection.

\begin{lemma}\label{lem:access}
There is an integer $m\ge1$, independent of the bridge and of $\eta$,
such that from some bridge vertex projecting within $L$ of $t$ one
can reach a direction at $t$ missing $W$ in at most $m$ Cayley steps.
\end{lemma}
\begin{proof}
Call an incident direction occupied if it meets $W$. Each edge at
$t$ in an occupied direction is crossed by a step geodesic of the
bridge, since these geodesics cover $W$. Translating the start of
such a step to $1$ puts $t$ in the finite subtree
\[
 F=\bigcup_{a\in S}[o_T,p(a)] .
\]
If $t$ has finite degree, choose, for every finite-degree vertex of
$F$ and each of its directions in $T$, a word projecting into that
direction from $1$. Such words exist since $T$ is the orbit hull.
Translating back, the maximum of these finitely many lengths suffices.

If $t$ has infinite degree then no orbit point equals $t$, and edge
stabilizers in $Q$ are finite by hypothesis. Follow a Cayley path
from the bridge to a vertex projecting into a missing direction,
which exists again by the hull property. The first step entering
any missing direction crosses the incident edge in the preceding
occupied direction. A bridge step crosses the same edge. Let
$q_1,q_2\in Q$ be the images of the starting vertices of the bridge
step and entering step, respectively. Then $q_1^{-1}q_2$ maps an
edge of $F$ to an edge of $F$. There are finitely many possibilities
for this element, since the maps between any two specified edges
form either the empty set or a coset of an edge stabilizer.
Starting at the bridge step, follow a fixed word lifting
$q_1^{-1}q_2$, then the entering generator. This gives the desired
projection even when the kernel of $\Gamma\to Q$ is infinite. In
both cases the chosen starting vertex projects within $L$ of $t$.
Taking the maximum of the required bounds proves the lemma.
\end{proof}

\subsection{Removing the ray constraint}
Let $J(x,y)$ sum the critical weights of all bridges from $x$ to $y$.

\begin{proposition}\label{prop:all}
We have $\norm J<\infty$ and $\norm{J_{\ge d}}\to0$ as $d\to\infty$.
\end{proposition}
\begin{proof}
Put $R=L(1+m)$ with $m$ from Lemma~\ref{lem:access}. If either
endpoint projects within $R$ of $t$, the bridge or its reverse is
counted by $D_R$, since both endpoint rays pass through $t$.

Otherwise take the extension from Lemma~\ref{lem:access}. Its entire
projected hull lies within $R$ of $t$. Read it backwards from the
missing direction, stop at the first actual vertex of the bridge,
and erase loops. The resulting path still starts in the missing
direction and intersects the bridge only at its last vertex, say $x_0$.
In the union of the two hulls choose a vertex farthest from $t$
within this missing direction. It is a leaf visited by the added
path. Retain the segment from such a visit to $x_0$. Its length $j$
satisfies $1\le j\le m$. The two original endpoint leaves persist,
since both are further than $R$ from $t$.

Cut the bridge at $x_0$ and direct the two halves towards the
original endpoints. Prepend the retained segment to each. The two
resulting walks are self-avoiding by first contact. Each has distinct
endpoint projections that are leaves of the enlarged hull and hence
of its own hull. Both are counted by $D_R$, since their common start
projects within $R$ of $t$. At least one of their displacements is at
least half that of the original bridge, by the triangle inequality.

Fix all choices in ties. Given the ordered pair of walks and $j$,
delete their common initial $j$ steps and reverse the first remaining
half to reconstruct the bridge. The pair carries an extra weight
$s^{2j}$. Summing over the common starting vertex by matrix
multiplication gives, for $d\ge0$,
\begin{align}
 J_{\ge d}\le{}&D_{R,\ge d}+D_{R,\ge d}^*\notag\\
 &+ms^{-2m}\bigl(D_{R,\ge d/2}^*D_R+
                        D_R^*D_{R,\ge d/2}\bigr).\label{eq:pad}
\end{align}
Apply Proposition~\ref{prop:oriented} at $d=0$ and as $d\to\infty$.
\end{proof}

\subsection{A contraction at finite length}
Let $K_d$ denote the total critical weight from $1$ of SAWs of
projected hull diameter at most $d$. Let $B_d$ be the corresponding
weight of bridges of displacement at most $d$. For integer $d\ge0$,
$B_d<\infty$ by Lemma~\ref{lem:levels}, since $k(v)$ is at most the
depth of $v$.

\begin{lemma}\label{lem:diam}
For every integer $d\ge0$ we have $K_d<\infty$.
\end{lemma}
\begin{proof}
Appending a fixed generator moving $o_T$ to a walk of diameter zero
gives a bridge. Hence $K_0\le B_L/s$. For a hull of positive diameter
at most $d$, cut at the first and last visits to any of its leaves.
The middle is a bridge if the two projections differ. If they agree,
split at a visit to another leaf between them, giving two bridges.
All leaves are visited, and a leaf stays a leaf in every nontrivial
subtree containing it.

The portions strictly before and after the cuts visit only nonleaves.
Their hulls have diameter at most $d-1$, since both endpoints of any
positive diameter of the original hull are leaves. Allow one joining
step for each nonempty exterior portion. Ignoring intersections and
translating the pieces gives
\[
 K_d\le K_0+(1+s\Delta K_{d-1})^2(B_d+B_d^2),
\]
which proves the claim by induction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:tree} for a tree action]
Let $E_N$ count, at weight $s$ per step, SAWs of length at most $N$
starting on a leaf of their projected hull. If the diameter is greater
than $2d$, at least one leaf of a diameter pair is at distance at
least $d$ from the initial projection. Cut at a visit to such a leaf.
The prefix is a bridge of displacement at least $d$ and the suffix
still starts on a leaf, including the case of a singleton hull.
The kernel for diameter at most $2d$ has row and column sums at most
$K_{2d}$ by dropping the leaf constraint and using reversal. Thus
\[
 \norm{E_N}\le K_{2d}+\norm{J_{\ge d}}\norm{E_N}.
\]
Choose an integer $d\ge1$ with $\norm{J_{\ge d}}<1/2$ using
Proposition~\ref{prop:all}. Since $E_N$ is bounded at each finite
cutoff, we have $\norm{E_N}\le2K_{2d}$ uniformly. Finally, cut any
walk at a visit to a projected leaf and reverse the prefix. Both
pieces start on a leaf of their respective hulls. Hence
\[
 \sum_{n=0}^N s^n C_n\le E_N^*E_N .
\]
Proposition~\ref{prop:equiv} proves \gap{}.
\end{proof}

\subsection{Free products}
\begin{proof}[Proof of the free product assertion of Theorem~\ref{thm:tree}]
For $Q=A*B$, take vertices the cosets $gA,gB$ of the two types,
joining $gA$ to $gB$ by an edge labelled $g$. This graph is connected
by generation. Along a simple cycle, including a possible double
edge, quotients $g^{-1}h$ of successive edge labels would alternate
between nonidentity elements of the two factors and telescope to $1$.
This contradicts the reduced word description of the free product.
Indeed, on lists of alternating nonidentity syllables, right
multiplication by a factor element appends a different type or
combines in the last factor, deleting an identity. These operations
obey the factor laws, and distinct reduced words send the empty list
to distinct lists. Thus the coset graph is a tree.

Left translation is edge-transitive with trivial edge stabilizers.
It preserves types and fixes no vertex since both factors are proper.
A fixed end would distinguish an incident edge at each vertex,
whereas its stabilizer acts transitively on at least two incident
edges. An invariant pair of ends would yield an invariant line and
hence, by edge transitivity, the entire tree would be a line. One
vertex type has degree greater than two. The action thus satisfies
all the hypotheses of the theorem.
\end{proof}

\section{One-ended examples}\label{sec:examples}

Let $H_2=C_5*C_6$ and $H_3=C_5*C_6*C_7$, where $C_p$ here denotes
the cyclic group of order $p$. Give each factor its two cycle
directions and use $H_r$ also for the resulting Cayley graph.
Consider the Cartesian products
\[
 X_r=H_r\square\Z\square K_{256},\qquad r=2,3,
\]
with separate generators, the complete graph using all nonzero
residues of $C_{256}$. Denote the adjacency norm of a graph $Y$ by
$\lambda_Y$.

\begin{proposition}\label{prop:examples}
Both $X_r$ are one-ended nonamenable Cayley graphs satisfying \gap{}.
Every transitive subgroup of their automorphism groups is unimodular,
and both graphs satisfy $(\Delta-1)\rho>\mu$. For the projection onto
$H_r$ the hypothesis of Theorem~\ref{thm:weighted} holds for $r=3$
and fails for $r=2$.
\end{proposition}

\begin{proof}
Projection onto $H_r$, grouping the last $r-1$ factors together,
gives \gap{} by Theorem~\ref{thm:tree}. We verify the remaining
assertions in turn.

\smallskip
\noindent\emph{Adjacency norms.}
Write elements of $H_r$ as reduced lists of nonzero residues.
To a syllable $j\in\{1,\ldots,p-1\}$ assign weight
\[
 w_p(j)=\frac{2^{-j}+2^{j-p}}{1+2^{-p}},
\]
and let $w$ be the product of the syllable weights, with $w(1)=1$.
For the adjacency operator $A$ the last factor of a nonempty list
contributes $5/2$ to $Aw/w$, by the two-neighbour recurrence with
$w_p(0)=w_p(p)=1$. Each other factor contributes $2w_p(1)$, equal
to $12/11,68/65,44/43$ for $p=5,6,7$, respectively. At the empty
list all factors use the latter rule. Thus
\begin{equation}\label{eq:adj}
 \lambda_{H_r}\le \frac52+(r-1)\frac{12}{11}<2r .
\end{equation}
Indeed, $Aw\le Dw$ gives
$|Af(x)|^2\le Dw(x)\sum_{y\sim x}|f(y)|^2/w(y)$, which sums to at
most $D^2\norm f_2^2$. Testing $2rI-A$ on indicators gives edge
expansion at least $2r-\lambda_{H_r}$, inherited by $X_r$ on summing
over slices.

\smallskip
\noindent\emph{The two projections.}
In $H_3$, take runs of lengths one to four with a constant sign,
changing factors at each run. Each run uses a new list length and
distinct nonzero last residues, so these walks are self-avoiding.
With $U(z)=\sum_{j=1}^4z^j$, their nonempty generating series is
$6U(z)\sum_{l\ge0}(4U(z))^l$. Since
$4U(5/24)=87145/82944>1$, it diverges already at some smaller
positive argument. Hence
\[
 \mu_{H_3}>24/5>103/22\ge\lambda_{H_3}.
\]
The moving operator is a direct sum of copies of this adjacency
operator and the weights are one.

For $H_2$ we have $\mu_{H_2}\le3$. The tree of nonbacktracking paths
from $1$, with adjacency by one-step extension, projects by endpoints
bijectively on each neighbourhood, the parent providing the reverse
edge. Closed walks at the root inject into closed walks of $H_2$ by
unique lifting. Each balanced up-down sequence of length $2l$ with
nonnegative partial sums has at least $3^l$ realizations in this tree.
Rotating after a minimum produces such a sequence from any balanced
one, with at most $2l$ preimages. For $l\ge1$ this gives
\[
 \lambda_{H_2}^{2l}\ge (A^{2l})(1,1)
 \ge \frac{3^l}{2l}\binom{2l}l
 \ge \frac{12^l}{2l(2l+1)} .
\]
Thus $\lambda_{H_2}\ge2\sqrt3>3$, excluding the hypothesis of
Theorem~\ref{thm:weighted} for this projection.

\smallskip
\noindent\emph{The full spectral radius.}
Here $\Delta=257+2r$. The indicator of the product of one vertex
of $H_r$, an interval of size $l$ and the clique has adjacency
Rayleigh quotient $255+2(l-1)/l$. Letting $l\to\infty$ gives
\[
 (\Delta-1)\rho\ge257(\Delta-1)/\Delta>256.
\]
A run in the clique has generating polynomial
$F(z)=\sum_{j=0}^{255}(255)_j z^j$, where $(255)_j$ is a falling
factorial and $(255)_0=1$. At $z=1/256$ the first sixteen terms
sum to at most sixteen. The term of index sixteen is less than one
and the subsequent ratios are at most $239/256$. Hence
$F(1/256)<16+256/17<32$. Split at steps outside the clique and
drop all exclusions between runs. This gives
\[
 F_{X_r}(z)\le F(z)\sum_{l\ge0}\bigl((2r+2)zF(z)\bigr)^l ,
\]
finite at $1/256$ since $2r+2\le8$. In particular $\mu_{X_r}\le256$.

\smallskip
\noindent\emph{Ends.}
Outside the finite set of lists of length at most $l$ in $H_r$,
the first $l$ syllables cannot change along edges. Arbitrarily many
such prefixes occur as $l$ grows, each with infinite extensions.
Thus $H_r$ has infinitely many ends. In $X_r$, enclose any finite
deletion in $D\times[-R,R]\times K_{256}$ for finite $D\subset H_r$.
The exterior is connected since the upper and lower parts communicate
through columns over $h\notin D$, and every exterior vertex can reach
them. The box is finite, proving one-endedness.

\smallskip
\noindent\emph{Unimodularity.}
Let $\mathcal A$ be a transitive automorphism subgroup. We check
$|\mathcal A_x y|=|\mathcal A_y x|$ for vertex stabilizers.
It suffices to do so on edges. Indeed, along a finite path the
intersection of all vertex stabilizers has finite index in each by
finiteness of spheres. The ratio of two such indices equals their
ratio over the pairwise intersection, hence the corresponding orbit
size ratio. The consecutive ratios telescope.

All simple cycles in $H_r$ lie in a single factor coset. Otherwise,
start a mixed cycle at a change of factor. Each run has constant
sign and is shorter than its factor order by simplicity, yielding
a nonempty reduced word for $1$. Thus in $X_r$ precisely the clique
edges lie in triangles. Removing them leaves copies of
$H_r\square\Z$, where every square is a coordinate rectangle.
Line edges lie in $2r$ squares and the other edges in two.
Removing the line edges now leaves copies of $H_r$, with factor
types distinguished by cycle length. These edge types are therefore
invariant under $\mathcal A$.

Each nonclique type gives two neighbours at every vertex.
A directed edge orbit and its reverse either agree or each use
one outgoing edge at every vertex, by transitivity. For a clique,
its setwise stabilizer acts transitively since the cliques form
invariant blocks. In the finite block every directed orbit has equal
constant in-degree and out-degree by counting pairs. These degrees
are precisely the two stabilizer orbit sizes since fixing one
endpoint preserves the block. This proves unimodularity.
\end{proof}

\section{Open questions}\label{sec:open}

Theorem~\ref{thm:main} reduces the critical bubble question on a
nonamenable Cayley graph to ruling out the polynomial growth in
\eqref{eq:power}. Even an upper bound of smaller order along a
subsequence would suffice. Neither the quotient comparison nor the
tree construction establishes such an estimate under nonamenability
alone. It is also open here whether failure of \gap{} has any
implication for failure of \eqref{eq:speed}. Thus the universal
ballisticity question \cite[Question~9.1]{GL} remains unresolved.

One difficulty with extending the joining argument is that a free
neighbour at a cut gives little control over the translated suffix.
For example, in $X_r$ use coordinates $(k,j)=t^k a^j$ for the line
generator $t$ and the order-five generator $a$. Delete the closing
edge from the cycle $t^N a t^{-N}a^{-1}$, $N\ge2$. The walk is
\[
 (0,0),\ldots,(N,0),\ (N,1),\ldots,(0,1).
\]
Inserting $a^{-1}$ after $1\le i<N$ steps and translating the
remaining walk gives
\[
 (0,0),\ldots,(i,0),\ (i,-1),\ldots,(N,-1),\
 (N,0),\ldots,(0,0).
\]
The inserted neighbour was outside the original path, yet the final
row repeats the whole initial row. Two such cuts $i<j<N$ give rows
from $0$ to $i$ at level $0$, from $i$ to $j$ at level $-1$, from
$j$ to $N$ at level $-2$, and from $N$ to $0$ at level $-1$, again
with collisions. A counting argument using local insertions would
have to control both global intersections and the number of ways
to undo the insertions.

\appendix
\section{Finding a witness with a spectral radius bound}\label{app:search}

The integer in \gap{} can sometimes be found without knowing the
connective constant. We give two procedures, neither with a running
time bound. The first uses only a decidable word problem and a spectral
radius bound.

\begin{theorem}\label{thm:search}
Suppose equality of words in $\Gamma$ is decidable and a rational
number $\theta$ with $\rho\le\theta<1$ is given. There is a search
that halts precisely when \gap{} holds and then returns a witness.
\end{theorem}
\begin{proof}
Enumerate rational $0<z<1$ and integers $m,L,j\ge1$ by increasing
bounds on the integers, numerators and denominators. In the notation
of Lemma~\ref{lem:join}, compute $H$, $X_m(z)$ and $X_{2m+L}(z)$
by word enumeration. In the right side of \eqref{eq:join} substitute
$\theta$ for $\rho$ and $X_m(z)$ for $M$. The result is a rational
upper bound $U$ on $M^2/4$. The first test is
\begin{equation}\label{eq:test1}
 U<(m+1)^2/16 .
\end{equation}
Let $\ell$ be the least positive integer with $(m\ell+1)2^{-\ell}<3/4$
and put
\[
 n_*=m\ell,\qquad D=\max_{0\le i\le n_*} z^i c_i.
\]
The second test is
\begin{equation}\label{eq:test2}
 z^j c_j>9(16 n_*^2 D^2)^2 .
\end{equation}

Suppose both tests pass. By \eqref{eq:test1}, $M<(m+1)/2$. Of the
$(m+1)^\ell$ length tuples in $G^\ell$, at least
$(m+1)^\ell/(n_*+1)$ have the same total length $k\le n_*$. Splitting
gives
\[
 z^k b_k\le(n_*+1)\left(\frac M{m+1}\right)^\ell<3/4 .
\]
In particular $k>0$. Division into blocks of this length and the bound
$z^i b_i\le D$ on remainders give $\sum_i z^i b_i\le4 n_*D$. If
$z\le s$, applying the series to a unit point mass yields
$\Bub(z/s)\le16 n_*^2D^2$. The second inequality of \eqref{eq:sus}
and $e<3$ contradict \eqref{eq:test2}. Thus $z>s$. Choose any
integer $p\ge1$ with $D(3/4)^p<1$ and return $p n_*$. There are at
least $p$ full $k$-blocks, so $z^{p n_*}b_{p n_*}<1$, proving \gap{}
at the returned length without having to identify $k$.

Conversely, under \gap{} we have $\mu>1$ by \eqref{eq:split} and
$\Bub(1)<\infty$ by Proposition~\ref{prop:equiv}. Hence
$c_i s^i=O_X(1)$ by Lemma~\ref{lem:sus}. At $z=s$ choose
$L=\lfloor\log m/(2\log 2)\rfloor$ for large $m$. Then $H=O_X(1)$,
$X_m(s),X_{2m+L}(s)=O_X(m)$ and
$(\theta+\mu/\Delta)^L\le\sqrt m$. Consequently
\[
 \frac{U}{(m+1)^2}
 =O_X\bigl((1+L^2)\theta^L+L^3/\sqrt m\bigr)=o(1).
\]
Fix a passing $m,L$. Continuity preserves \eqref{eq:test1} at some
rational $z$ just above $s$ and below one. Then $z^jc_j\ge(z/s)^j$
eventually gives \eqref{eq:test2}. This proves termination.
\end{proof}

\section{Finding a witness from effective tree data}\label{app:tree}

We use the tree, base vertex and notation of
Sections~\ref{sec:geometry}--\ref{sec:all}. A cylinder in the space
of ends specifies one side of an edge, according to which component
eventually contains the ray.

\begin{theorem}\label{thm:effective}
Assume the tree action of Theorem~\ref{thm:tree} and a decidable word
problem in $\Gamma$. Suppose the action and $o_T$ are given so that
finite orbit paths, geodesics, directions and translations of edges
are computable, and emptiness of finite Boolean combinations of end
cylinders is decidable. Then a witness to \gap{} can be found by a
terminating search.
\end{theorem}

For example, these assumptions hold for a quotient onto a free product
of two finite cyclic groups as in Theorem~\ref{thm:tree}, given the
generator images and decidable equality upstairs. The coset tree can
be computed with reduced lists. The hull is the full subdivided tree
by edge transitivity and the presence of the axis. To test a Boolean
combination, take the finite subtree spanned by the tested edges
and examine its outward directions. Each continues to an end since
the original degrees are at least two.

\subsection{Lower bounds on the connective constant}
Fix connecting walks as in Lemma~\ref{lem:connect}, which can be
found by enumerating pairs of words and checking its finite conditions.
Retain the bounds $M,L$ of Section~\ref{sec:geometry}.
For a rational $0<t<1$, now used as a fugacity, seek a finite family
of distinct bridges from $1$ of one type and equal positive projected
displacement, whose total weight at $t$ exceeds $t^{-M}$.

\begin{lemma}\label{lem:cert}
Such a family exists exactly when $s<t$.
\end{lemma}
\begin{proof}
The terminal nodes at fixed displacement form an antichain. Thus
\eqref{eq:decode} with $D=1$ bounds the critical weight for a fixed
type by $s^{-M}$, excluding a passing family at $t\le s$.

Conversely, suppose $t>s$ and no family passes. By finite truncation
and summation over types the weight at each displacement is at most
$4t^{-M}$. All bridges of length at most $n$ therefore have total
weight at most $4Ln t^{-M}$. The weight of walks of diameter zero
is at most $4t^{-M-1}$, by appending one fixed generator moving $o_T$,
which gives a fixed positive displacement.

For a walk starting on a projected leaf, let $d_1>0$ be its projected
diameter and cut at the last visit to any leaf of its hull. The prefix
is one bridge, or two if its terminal projection is the starting
projection, by splitting at a different leaf. This prefix visited both
ends of a diameter, so it used at least $d_1/L$ steps. The suffix
starts on a leaf and has strictly smaller diameter, since it visits
at most one original leaf and both endpoints of any diameter of the
original hull are leaves. Iterate until the diameter is zero. Positive
diameters strictly decrease, so $r$ iterations require at least
$r(r+1)/(2L)$ steps.

For a general walk split at a leaf and reverse the prefix. Each half
is now specified by at most $2\lfloor\sqrt{2Ln}\rfloor$ bridges
followed by a walk of diameter zero. Normalize the pieces to start
at $1$. Translation reconstructs both halves from these lists, and
reversing the first half and placing the original start at $1$
recovers the walk. Thus for $n\ge1$,
\[
 c_nt^n\le
 \left[4t^{-M-1}\sum_{a=0}^{2\lfloor\sqrt{2Ln}\rfloor}
                 (4Ln t^{-M})^a\right]^2 .
\]
The logarithm of this bound is $O(\sqrt n\log(n+2))$, contradicting
$c_nt^n\ge(t/s)^n$.
\end{proof}

\subsection{Upper bounds on operator norms}
For a variable end $\eta$ consider kernels of the form
\begin{equation}\label{eq:finite}
 U^\eta(x,xg)=u_g(x^{-1}\eta)
\end{equation}
with finitely many relative elements $g$ and nonnegative functions
$u_g$ constant on finite Boolean partitions by end cylinders. A cover
of such a family $K$ is a finite collection of these families whose
sum dominates $K$ entrywise for every $\eta$. For a member $U$ put
\[
 R(U)=\sup_\xi\sum_g u_g(\xi),\qquad
 D(U)=\sup_\xi\sum_g u_g(g\xi).
\]
These are uniform row and column bounds. For the latter, fix the
terminal vertex $y=xg$ and take $\xi=y^{-1}\eta$. Charge the member
$\sqrt{R(U)D(U)}$, and define the cost of the cover as the sum of
the charges. This bounds $\norm{K^\eta}$ for every $\eta$. For
rational data both suprema and the domination checks use finite
refinements of the partitions. The costs admit rational upper bounds
of arbitrary precision.

Let $\mathfrak p(K)$ be the infimum of cover costs using real
coefficients. It is finite, monotone, subadditive and homogeneous for
nonnegative scalars. Moreover,
\[
 \mathfrak p(K^*)=\mathfrak p(K),\qquad
 \mathfrak p(KJ)\le\mathfrak p(K)\mathfrak p(J).
\]
Indeed, transposition replaces relative $g$ by $g^{-1}$ and evaluates
the function at $g\xi$. A product combines relative steps $g,h$
using $u_g(\xi)v_h(g^{-1}\xi)$ at $gh$. These functions still use
finite cylinder partitions, and row and column bounds multiply
separately. Take all pairs of members of two covers and then take
infima.

\begin{lemma}\label{lem:cover}
For the end-independent families of critical partial sums,
\[
 \sup_N\mathfrak p\left(\sum_{n=0}^N s^n C_n\right)<\infty .
\]
\end{lemma}
\begin{proof}
We detail how the tree estimates give finite covers. Write
$J_{\ge d}^{(N)}$ for the kernel in \eqref{eq:pad} restricted to
bridges of length at most $N$. The right side there can use length
cutoff $N+m$ throughout, since each new path adds at most $m$ steps.
At any finite cutoff the oriented kernels are of the form
\eqref{eq:finite}. Indeed, distance from a node to a ray from a
second node is determined by where the ray leaves their finite
joining segment. This involves only finitely many cylinders in
coordinates translated back to $o_T$.

The reverse count $k(p(y^{-1}x))$ depends only on the relative
element $x^{-1}y$. At finite cutoff there are only finitely many
counts and the root paths use only finitely many choices of
designated children. For each count take one cover member, using
the uniform row and column bounds of Proposition~\ref{prop:oriented}.
The summable majorant there bounds the cost independently of the
cutoff, and its distance-tail argument gives costs tending to zero
uniformly in the cutoff as $d\to\infty$. The product and transpose
rules applied to \eqref{eq:pad} now give
\[
 \lim_{d\to\infty}\sup_N \mathfrak p(J_{\ge d}^{(N)})=0 .
\]
In the recursion for $E_N$ the prefix length is at most $N$, and the
small-diameter kernel itself is a cover member with charge at most
$K_{2d}$. Thus
\[
 \mathfrak p(E_N)\le K_{2d}+
       \mathfrak p(J_{\ge d}^{(N)})\mathfrak p(E_N).
\]
Choose $d$ making the coefficient less than $1/2$ uniformly. The
final domination by $E_N^*E_N$ proves the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:effective}]
Let $U_n=\sum_{i=0}^n s^i C_i$. The $n+1$ splits give
\[
 (n+1)s^n\mathfrak p(C_n)\le\mathfrak p(U_n)^2 .
\]
By Lemma~\ref{lem:cover}, $s^k\mathfrak p(C_k)<1$ for some $k\ge1$.
Since \gap{} implies $s<1$, this strict bound persists at some
rational $s<t<1$. A cover of $t^k C_k$ of cost less than one can
be chosen rational by rounding the finitely many coefficients up
sufficiently little.

Enumerate by increasing finite bounds the rationals $t$, families
of bridges in Lemma~\ref{lem:cert}, integers $k$, relative supports
specified by words, finite cylinder descriptions and rational cover
data. Enumerate the actual $k$-step SAWs by word equality. Require
the lower test of Lemma~\ref{lem:cert} and a cover of $t^k C_k$
of cost strictly below one, including rational upper bounds on the
square roots. The preceding argument proves termination. A passing
choice gives $\norm{C_k}<t^{-k}<\mu^k$. The search uses neither the
critical point nor the designated children as input.
\end{proof}

\bibliographystyle{plain}
\bibliography{refs}
\end{document}